\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,hyperref,enumitem}
\hypersetup{hidelinks}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\AP}{\mathcal A}
\newcommand{\BP}{\mathcal B}
\newcommand{\PP}{\mathcal P}
\newcommand{\NN}{\mathop{\rm N}}
\newcommand{\NZ}{\mathsf{NZ3Test}}
\newcommand{\CE}{\mathsf{CleanExt}}
\newcommand{\R}{\mathbb R}
\newcommand{\cl}{\operatorname{cl}}
\title{Undecidability of Nonzero Triadic Satisfiability\\
and of Faithful Orthomodular Extensions}
\author{Joaquim Reizi Higuchi\\\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: 0009-0006-1392-3770}
\date{December 2026, v0.1.1}
\begin{document}
\maketitle
\begin{abstract}
We study finite lists of orthogonal unit partitions on named nonzero events, allowing different names to have equal values, and requiring realization in an abstract orthomodular poset (OMP). Both existence of an arbitrary OMP model and existence of a finite OMP model are undecidable, already for literal tests of length three. We obtain two effective equivalences from a finitely presented group and a word: arbitrary model existence detects nonidentity, and finite model existence detects survival in a finite quotient. The reduction forces commuting free-group actions by relative complements along paired square loops. An explicit normal orthogonality graph over group-valued voltages supplies the converse models. A seven-triad gadget enforces an endpoint disequality purely by nonzero unit partitions, and can be attached at two nonadjacent atoms while faithfully preserving every old orthogonal sum. A carrier-and-transfer construction converts mixed-arity tests into clean finite orthoalgebras whose faithful extension to an OMP preserves all old normalized real states, with exact size-class preservation. Thus finite faithful all-state extension of finite orthoalgebras is undecidable even on these sources; a fixed Baumslag--Solitar input has a countable faithful all-state extension but no finite faithful extension, even without the state requirement. We supply a reproducible fixed instance, distinguish unbounded-rank from bounded-rank and Hilbert-space problems, and give a non-atomic interval-refinement proof of the extension construction.
\end{abstract}

\section{Introduction}
Orthomodular posets (OMPs) axiomatize finite orthogonal summation without requiring arbitrary binary joins. Their partial-sum formulations make them a natural abstract class for finite measurement scenarios, but the realizability and extension problems depend sensitively on the target semantics. In particular, a finite list of proposed partitions may identify distinct input names, and a sum-preserving injection of a finite partial structure into an OMP need not reflect all old nonorders. We investigate precisely these two questions, including the requirement that all old normalized states extend to one common target.

A \emph{literal nonzero unit test} is a finite list of distinct label symbols that must be assigned nonzero, pairwise orthogonal elements summing to the unit. Labels may repeat across tests and their values may coincide unless forbidden by the tests. The problem \(\mathsf{NZTest}\) asks whether an arbitrary finite test list has an OMP model, and \(\NZ\) restricts every test to arity three. In finite-model versions the target carrier must be finite. Throughout, unless a rank bound is stated explicitly, the OMP target is unrestricted in orthogonal rank.

A finite OA has a \emph{faithful all-state OMP extension} if it admits an injective map preserving bounds, complement and every defined old sum, into an OMP in which every normalized real additive state on the source extends along the same map. Additional sums are permitted. This does not require reflection of arbitrary nonorders. In Section~\ref{sec:clean} we specify a restricted, effectively recognizable class of clean finite triadic OA sources sufficient for the reduction.

The main results are as follows.
\begin{theorem}[Unrestricted group reduction, proved in Sections 3--\ref{sec:clean}]\label{headline}
Given a finite group presentation \(P=\langle g_1,\ldots,g_k\mid r_1,\ldots,r_m\rangle\), its group \(Q\), and a word \(w\), one can effectively construct a finite NZ3Test system \(T(P,w)\) and a finite clean OA \(E(P,w)\). Then
\begin{align*}
 T(P,w)\text{ has an OMP model}
 &\iff E(P,w)\text{ has a faithful all-state OMP extension}\\
 &\iff w\ne1\text{ in }Q,\\
 T(P,w)\text{ has a finite OMP model}
 &\iff E(P,w)\text{ has a finite faithful all-state OMP extension}\\
 &\iff w\text{ survives in a finite quotient of }Q.
\end{align*}
The transformations are polynomial in the explicit presentation and word length. In the implication from an extension of the constructed source to a group condition, injective preservation of old sums alone suffices; the positive direction gives all-state preservation.
\end{theorem}

\begin{theorem}[Consequences, proved in Section~\ref{sec:conseq}]\label{headdec}
Arbitrary-model existence and finite-model existence for \(\NZ\) are both undecidable. The analogous arbitrary and finite faithful all-state extension predicates are undecidable even on the clean finite OA sources. Consequently the general finite OA faithful all-state finite OMP extension problem is undecidable. A fixed finite NZ3 input, and a fixed finite clean OA, have respectively a countable model and a countable faithful all-state extension but no finite one; the latter has no finite faithful old-sum-preserving extension even without the state condition.
\end{theorem}

The ordinary and finite-quotient group problems used to obtain the two negative decision results are different established problems: Novikov--Boone \cite[Boone, p.~207]{Nov,Boone} for ordinary words, and Bridson--Wilton \cite[author v3, Theorems A and 2.1]{BW} for existence of a nontrivial finite quotient. For our group-theoretic input the nonidentity equivalence is exact, rather than a transfer of a Hilbert-space representation obstruction. The fixed finite-model counterexample uses \(\mathrm{BS}(2,3)\) and a word whose nontriviality and vanishing in all finite quotients are proved directly.

\paragraph{Related results and semantic scope.}
Fritz \cite[corrected arXiv v5, Theorems 1 and 14]{Fritz} proves undecidability for quasi-identities of closed subspaces of complex Hilbert spaces, via projection relations for finite hypergraphs; we use the corrected author version rather than relying on the published version alone. Dawar and Shah \cite[Theorems 4.5, 6.9, 6.16, 7.4 and Corollary 7.5]{DawarShah} prove NP-completeness for satisfiability over all nontrivial Kochen--Specker partial Boolean algebras, \(\exists\mathbb R\)-completeness for projector satisfiability at fixed real dimension at least three or fixed complex dimension at least four, and undecidability for both variable finite dimension and arbitrary dimension over each of the real and complex fields (finite-dimensional satisfiability is RE-complete). These results concern different signatures and semantic model classes, not arbitrary OMP carriers with the literal nonzero convention used here. The free orthomodular partial-algebra construction of Burmeister and Maczynski \cite[Theorem 7, pp.~717--718]{BM} does not provide finite realizations of arbitrary finitely constrained presentations or decide the present all-state extension predicate. Greechie-style Boolean diagrams \cite[Theorem 2 and Fig.~9]{Greechie} and the normal orthogonality-space reconstruction \cite[author version, Def.~2.2 and Props.~2.5,2.9]{PV} supply the underlying graph and block tools. Our use of these is explicit: the group action is obtained in arbitrary OMPs by relative complements; the converse graph model is verified on every block split; and its disequality is eliminated using a finite positive gadget, not assumed as extra syntax. We claim no priority over any existing result with the same exact semantics that may not yet have been located.

\paragraph{Organization.}
We first record elementary OMP and graph facts. We then construct mating maps and two commuting group actions, give normal group-voltage models and analyze an endpoint obstruction, before eliminating the inequality by seven triads. The separate carrier-and-transfer section treats arbitrary-arity tests, constructs the finite clean OA, and proves both its forward recovery and its non-atomic all-state extension. Finally we prove the main consequences with the explicit fixed-input size certificate and precise scope for the original finite-extension question.

\section{Preliminaries}
An orthoalgebra (OA) is a partial commutative associative sum structure with a zero and unit, unique complements and no nonzero self-sums. Its induced order is \(a\le b\) iff \(a\oplus c=b\) for some \(c\). In an OMP, equivalently an orthocoherent OA, every finite pairwise orthogonal family has a joint sum and that sum is its least upper bound \cite[arXiv v1, Section 2 and Prop.~2.3]{HY}. For \(x\le p\), the relative difference \(p\ominus x=p\wedge x'\) exists, uniquely satisfying \(x\oplus(p\ominus x)=p\); the interval \([0,p]\) has the induced relative OMP structure with unit \(p\). These statements do not require any arbitrary meets. Taking a subelement preserves orthogonality to another event. Finite orthogonal sums are summable in any order: their pairwise orthogonality permits the next member to be added because its complement bounds every preceding member and hence their join.

A normalized state is a map to \([0,1]\), equal to one on the unit and additive on defined orthogonal sums. It is monotone and sends the complement to one minus the value. A faithful extension as defined in the introduction need not be a lattice embedding. For a finite source OA, its state space is the rational polytope described by normalization, nonnegative values and its defined sum equations.

The \emph{orthogonal rank} is bounded by \(d\) when no \(d+1\) pairwise orthogonal nonzero elements exist. In an OMP of finite rank, every nonzero event is an orthogonal sum of finitely many atoms: a proper nonzero subelement of a non-atom and the nonzero relative difference split it, and repeated splitting eventually reaches the rank bound. Its atoms form a simple graph with adjacency meaning orthogonality. For a vertex subset \(S\), write \(\NN(S)\) for its common neighborhood, \(\NN(\varnothing)\) for the full vertex set, and \(\cl(S)=\NN(\NN(S))\). A block is a maximal clique. The join of any clique in the atom graph sums to one exactly when the clique is maximal, since any nonzero complement contains an atom.

We use the following published graph reconstruction. In the terminology of Paseka--Vetterlein \cite[author version, Def.~2.2, Props.~2.5(5),2.9]{PV}, a normal orthogonality space has complete cross-orthogonality between common neighborhoods of complementary cells of any split of a maximal orthogonal set. Its orthogonal-clique closures, ordered by inclusion with complement \(\NN\), form an OMP. Strong irredundancy means that singleton closures are singletons. For graphs of clique number at most four, normality and strong irredundancy are equivalent to the local tests
\begin{align}
 \NN(B\setminus\{x\})&=\{x\}\quad (x\in B),\tag{A}\label{eqA}\\
 \NN(U)&\perp\NN(V)\quad (B=U\dot\cup V,\ |U|=|V|=2).\tag{R}\label{eqR}
\end{align}
Indeed (A) gives singleton splits, and choosing a block through a vertex proves its singleton closure. All remaining nontrivial splits at this rank are the two-plus-two splits (R); empty cells are automatic. Conversely normality and strong irredundancy give (A),(R). Thus such a graph gives the OMP
\[
               \PP(G)=\{\cl(C): C\text{ a clique, including }\varnothing\},
\]
whose atoms are the singleton vertices and whose rank is at most four. Bounded clique size suffices even for infinite graphs. In this OMP, orthogonal joins of clique-closure events are represented by unions of cross-adjacent representative cliques. For a block split \(C\dot\cup E\), the corresponding two closure events are complementary. These facts also follow from the stated reconstruction theorem.

\section{Relative-complement dynamics at arbitrary rank}\label{sec:mating}

For any unit partition \(a\oplus b\oplus x\oplus y=1\) (even with zeros), each two-plus-two split gives two complementary events. For example
\begin{equation}\label{split}
                (x\oplus b)'=y\oplus a .
\end{equation}
If \(p\perp x,b\) then \(p\le (x\oplus b)'=y\oplus a\), and if \(q\perp y,a\) then \(q\le x\oplus b\). Thus \(p\perp q\). This is the rank-free rectangular rule for actual events, not an assumption about atom graphs.

Let \(\AP,\BP\) be nonempty finite pin-symbol sets, assigned events with every \(a\in\AP,b\in\BP\) orthogonal, as imposed by their prescribed unit partitions. For arbitrary events \(x\), define the symbol-indexed profiles
\[
 \AP_x=\{a\in\AP:x\perp a\},\qquad
 \BP_x=\{b\in\BP:x\perp b\},\qquad
 D=\{x:\AP_x,\BP_x\ne\varnothing\}.
\]
In particular \(0\in D\); we do \emph{not} exclude zero from intermediate event values. For \(a\in\AP_x,b\in\BP_x\), all three terms are orthogonal, so define
\begin{equation}\label{mate}
                 f_{ab}(x)=(a\oplus b\oplus x)'.
\end{equation}
This is a unique event of \(D\), orthogonal to \(a,b,x\). It can be zero; no assumption of a fourth \emph{atom} or even a nonzero fourth event is made. Equivalently it is the relative complement of \(x\) in \([0,(a\oplus b)']\). Thus \(f_{ab}^2(x)=x\), a total involution on its exact domain \(\{x:x\perp a,b\}\). If the model interprets a prescribed partition \(a\oplus b\oplus x\oplus y=1\), uniqueness of complement gives \(y=f_{ab}(x)\), including any equalities among zero values. The designated input variables themselves remain nonzero.

Define \(\sim_A\) and \(\sim_B\) on \(D\) by the equivalences generated by two-step mating paths with one repeated \(A\)-color, respectively one repeated \(B\)-color.
\begin{lemma}[Rank-free transport]\label{transport}
The \(A\)-profile is constant on each \(\sim_A\)-class. Each \(A\)-color \(a\) in the common profile determines an involutive mate-class operation, independent of the representative and its choice of \(B\)-color. The dual assertions hold for \(B\). For a path
\[
           x\xrightarrow{(a,b)}y\xrightarrow{(a,d)}z
\]
the two occurrences of the \(A\)-color \(a\) may be replaced by any \(c\in\AP_x\), keeping \(B\)-colors \(b,d\), with exactly the same endpoint \(z\). The dual replacement also holds.
\end{lemma}
\begin{proof}
If \(x=f_{ab}(y)\) and \(z=f_{ad}(y)\), then for \(c\in\AP_x\) the pin cross-orthogonality gives \(c\perp b\). Hence \(c\perp x,b\) and \(z\perp y,a\). The split \(ya\mid xb\) of the first unit partition implies \(z\perp c\) by \eqref{split}. Using \(ya\mid zd\) proves the reverse inclusion, so profiles agree. The dual argument proves \(B\)-profile equality.

For the path in the lemma put \(y_1=f_{cb}(x)\). Three actual unit equations now hold:
\[
\begin{split}
 x\oplus a\oplus b\oplus y&=1,\\
 y\oplus a\oplus d\oplus z&=1,\\
 x\oplus c\oplus b\oplus y_1&=1.
\end{split}
\]
By uniqueness of complementary sums, the first two give \(x\oplus b=d\oplus z\), and the first and third give \(a\oplus y=c\oplus y_1\). The two events \(x\oplus b,\ a\oplus y\) are complementary. Within each right-hand pair, orthogonality is already given by its original unit partition. Every subelement of the first sum is orthogonal to every subelement of the second complementary sum, by order reversal of complement. Thus all four right-hand terms are pairwise orthogonal; associativity of their defined sum in the OMP and the complementary-sum equality give the \emph{actual} unit identity
\[
                      z\oplus d\oplus c\oplus y_1=1 .
\]
Consequently \(f_{cd}(y_1)=z\). This replacement of the former four-clique argument is essential: at unlimited rank a four-clique need not sum to one. The proof uses actual sums and works with zero values throughout.

All \(a\)-mates of one event have that event as common \(a\)-mate, hence are in one \(\sim_A\)-class. Across any generating path of \(\sim_A\), the replacement just proved gives a common mate for any other \(A\)-color in the shared profile. Thus the \(a\)-mate class is unchanged across the equivalence generator and its transitive closure. Involutivity follows from \(f_{ab}^2(x)=x\). All arguments dualize.
\end{proof}

\section{Forcing two commuting free-group actions}
We next specify the finite data and the needed action extraction. Let \(P=\langle g_1,\dots,g_k\mid r_1,\dots,r_m\rangle\), \(F=F(g_1,\ldots,g_k)\), and \(Q=F/N\), where \(N\) is the normal closure of the relators and \(\pi:F\to Q\). The input word \(w\) is a displayed string. One may pad a zero-generator presentation by a dummy generator with relator that generator equals \(1\); delete empty relators and replace the empty word by \(g_1g_1^{-1}\). These are syntactic operations.

Take two copies \(U,V\) of the bouquet of \(k\) squares with common base 0, with each square traversed around its prescribed orientation. Give each edge a separate pin color of the corresponding set \(\AP,\BP\). Let \(a_0,b_0\) be the first edge of the first square in \(U,V\), respectively. The \(i\)-th square loop represents the free generator \(g_i\). The first three edges of each square form a spanning tree, and the closing edge gives the free generator. Give the common base and each opposite corner parity zero, the other corners parity one, and write this function \(\chi\). The following are actual \emph{unit equations} on the named events:
\begin{enumerate}
\item For each \(a,b\) in opposite pin sets prescribe a four-term unit partition including \(a,b\) and two fresh symbols.
\item Supply reference events \(R_u,S_v\), with \(R_0=S_0=O\). For each oriented \(U\)-edge \(a:u\to u'\), prescribe \(a,b_0,R_u,M_a\) as a unit partition. On the first three edges of each square take \(M_a=R_{u'}\). For the closing edge of square \(i\), introduce fresh \(M_a\) and a prescribed simultaneous four-step path from \(O\) to \(M_a\): bounce along \(a_0\) in \(U\), traverse the inverse \(i\)-th square in \(V\). A paired path asserts a unit partition containing its two pin colors and its consecutive current/next symbols at each step, with fresh internal symbols. This closing path certifies \(M_a\sim_A R_0\). Supply the dual \(B\)-reference partitions and paths.
\item Write \(\alpha(p)\) for the \(U\)-loop of a word \(p\in F\) synchronized with repeated back-and-forth traversals of \(b_0\), and \(\beta(p)\) dually. Prescribe \(\alpha(g_i)\beta(g_i)\) from \(O\) to \(O\) for each \(i\), and \(\alpha(r_j)\) from \(O\) to \(O\) for each \(j\).
\item Prescribe \(\alpha(w)\) from \(O\) to a fresh \(W\). Impose \(O\ne W\).
\end{enumerate}
All named variables in this finite list are required nonzero. Here \emph{no variable is asserted atomic}. Denote the list of unit equations by \(A(P,w)\). The count is \(16k^2+24k+4\sum_j|r_j|+4|w|\) four-term unit equations. The syntax is produced without testing any group equality.

\begin{lemma}[Rank-free action]\label{action}
In every arbitrary-rank OMP realizing the specified reference equations there is a right action of \(F\times F\) on the nonempty set
\[
                        D_{00}=\{x\in D:x\sim_A R_0,\ x\sim_B S_0\}.
\]
Its generator maps follow the paired square loops \(\alpha(g_i),\beta(g_i)\). These are total bijections, and the specified paths act on their named endpoints.
\end{lemma}
\begin{proof}
Let \(D_{uv}=\{x\in D:x\sim_A R_u,x\sim_B S_v\}\). Incident colors at a vertex belong to the appropriate reference profile, either by the outgoing unit equations or by transporting the incoming mate profile along its reference equivalence path. By Lemma~\ref{transport} the common profile on each \(\sim_A\) or \(\sim_B\) class contains those colors, and the corresponding mate-class maps act in both directions along each reference edge. Thus if \(a:u\leftrightarrow u',b:v\leftrightarrow v'\) are incident, \(f_{ab}\) is a total involutive bijection \(D_{uv}\leftrightarrow D_{u'v'}\). The type sets are allowed to overlap, and arbitrary zero-valued intermediate events are still in the exact domains as needed. No nonzero condition is imposed on those intermediate events unless they are explicitly named input variables. The marked path equations force their next values by complement uniqueness.

Each based square action is therefore an invertible map of \(D_{00}\) with its reversed path as inverse; each family gives a right free-group action. The two families commute: in a synchronized path, replacing a two-step backtrack in one projection by another incident backtrack preserves the endpoint by Lemma~\ref{transport}. To slide a backtrack past a preceding edge \(e\), replace \(e\,d\,d\) by \(e\,e\,e\) (change the last two steps to the backtrack along \(e\)), then choose a new backtrack in the first two positions while retaining the final \(e\). The reverse slide is also valid. Holding one projection fixed at each replacement, the paired paths for a first-factor square \(p\) followed by a second-factor square \(q\), namely \((p\,a_0^4,b_0^4q)\), can be transformed to \((a_0^4p,q\,b_0^4)\), the opposite order. Each power means back-and-forth traversals. Each replacement acts on every relevant tagged set, so equality holds on the entire domain \(D_{00}\). This proves commutation of both actions and hence of the direct product.
\end{proof}

\section{Group-voltage realizations and the one-disequality equivalence}
For any group \(H\) with a homomorphism \(\rho:Q\to H\) define the following graph. When \(\rho(\pi(w))\ne1\) it also detects the marked inequality. For the arbitrary-carrier direction take \(H=Q,\rho=\operatorname{id}\), and for the finite direction take the finite quotient. Give the oriented closing edge of the \(i\)-th square voltage \(\rho(\pi(g_i))\), and give each spanning-tree edge voltage \(1\); reverse traversals have inverse voltage. Take the \(8k\) pins with all cross-edges between the \(A\)- and \(B\)-sides and no edges within a side, and variable vertices
\[
                    X=\{(u,v,h):\chi(u)=\chi(v),\ h\in H\}.
\]
A variable is adjacent to the \(A\)-pins of edges incident to \(u\) and \(B\)-pins of edges incident to \(v\). For the traversals of incident colors \(a:u\to u', b:v\to v'\), with voltages \(g,\ell'\), make its variable neighbor
\begin{equation}\label{step}
                      (u',v',g^{-1}h\ell').
\end{equation}
There are no other variable edges. Reversing both traversals recovers the original vertex. Every variable edge changes the common base parity, so the variable graph is bipartite and has no loops.

\begin{lemma}\label{model}
This graph has precisely four-cliques as maximal cliques, satisfies (A),(R), and realizes the unit equations specified above, including the inequality whenever the chosen group detects the word.
\end{lemma}
\begin{proof}
We first verify normality, independently of the marked input. The pin graph and the variable graph are both bipartite. Any variable edge has a unique pair of pin colors because the base graph is simple (the two base endpoints determine their connecting edge in each graph). All triangles have exactly one complementary vertex: a triangle of one pin from each side and one variable has exactly its mate \eqref{step}, with no pin common neighbor; a triangle of two adjacent variables and one pin has exactly the other pin color, and no variable common neighbor since the variable graph is bipartite. These are all types. Thus no five-clique exists, every triangle lies in exactly one four-clique, and (A) holds on these blocks. Every pin-pair edge has variables completing it (choose same-parity endpoints on both edges), every variable--pin edge has a second incident pin color, and every variable edge has its two pins. All vertices and edges are covered, so maximal cliques are exactly the four-cliques.

For (R), take a block \(a,b,x,y\) where \(x=(u,v,h)\) and \(y=(u',v',g^{-1}h\ell')\). In the split \(ab\mid xy\), the common neighbors of \(xy\) are exactly \(a,b\), so cross-adjacency holds. For \(ax\mid by\), the common neighbors on the first side are \(B\)-pins incident to \(v\) and the variables
\[
                 p=(u',v_d,g^{-1}h\ell_d)
\]
from the moves of \(x\) with \(a,d\); on the second side they are \(A\)-pins incident to \(u'\) and the variables
\[
                 q=(u_c,v,g_c^{-1}g^{-1}h)
\]
from the moves of \(y\) with \(c,b\) (using inverse voltage \((\ell')^{-1}\)). The pin cross-edges are given; each first-side variable has first base coordinate \(u'\), and each second-side variable has second base coordinate \(v\). Thus the two mixed cross-adjacency conditions hold. Moving \(p\) along \(c,d\) (reversing \(d\)) gives \((u_c,v,g_c^{-1}g^{-1}h\ell_d\ell_d^{-1})=q\); hence all variable cross-edges hold. The split \(ay\mid bx\) is the same calculation with \(x,y\) interchanged. This proves every (R) requirement and the reconstruction gives an OMP of rank four.

We now assign the marks. Choose the even endpoints of each pair of pin edges and the identity coordinate to start its certificate, and the mate by \eqref{step}. For references choose \(R_u=(u,v_{\chi(u)},1)\), \(S_v=(u_{\chi(v)},v,1)\), where \(u_0=v_0=0\) and \(u_1,v_1\) are the other endpoints of \(a_0,b_0\) (these indices denote parity representatives here). Thus \(O=(0,0,1)\). Along the spanning-tree reference edges the voltage is 1 on both sides, giving exactly the assigned endpoint references. A closing \(U\)-edge has endpoint \((0,0,\rho(\pi(g_i))^{-1})\), and \(\beta(g_i^{-1})\) takes \(O\) to this same value. Dually the closing \(V\)-edge has endpoint \((0,0,\rho(\pi(g_i)))\), reached by \(\alpha(g_i^{-1})\) from \(O\). Hence reference endpoints and equivalence paths hold. On base variables the paired paths act by
\[
 \alpha(p):(0,0,h)\longmapsto(0,0,\rho(\pi(p))^{-1}h),\qquad
 \beta(p):(0,0,h)\longmapsto(0,0,h\rho(\pi(p))).
\]
Every diagonal loop and relator loop returns \(O\) to \(O\), since the group relations hold in \(H\). The path for \(w\) ends at \(W=(0,0,\rho(\pi(w))^{-1})\), distinct from \(O\) if the chosen group detects the word. Their common base type means distinct such endpoints are nonadjacent in this graph because their base coordinates agree. All path steps are actual unit four-blocks. This realizes the full presentation.
\end{proof}

The voltage graph has \(8k+((k+1)^2+(2k)^2)|H|\) vertices if \(H\) is finite, from the two parity classes of the base graph. For \(H=Q\) it is countable. No residual finiteness of \(Q\) or word-problem algorithm is assumed in constructing the arbitrary-carrier witness.

\begin{theorem}[One-disequality equivalence]\label{eqgroup}
The unit equations \(A(P,w)\) with the explicit condition \(O\ne W\) have an arbitrary OMP realization if and only if \(\pi(w)\ne1\) in \(Q\), and a finite OMP realization if and only if \(\pi(w)\) survives in a finite quotient of \(Q\). No rank bound is imposed on the required realization.
\end{theorem}
\begin{proof}
In any realizing OMP use the action of Lemma~\ref{action} and let \(K\) be the stabilizer of \(O\). The diagonal and relator paths force \((g_i,g_i),(r_j,1)\in K\). Diagonal conjugation gives \((N,1)\subseteq K\). The word path forces \((w,1)\notin K\), since its endpoint \(W\ne O\); in particular \(w\notin N\). If the OMP is finite, the action set is finite and \(J=\{g:(g,1)\in K\}\) is finite-index in \(F\), contains \(N\) and excludes \(w\). The kernel of the action of \(Q\) on the finitely many cosets of \(J/N\) is a finite-index normal subgroup contained in \(J/N\), whose quotient detects \(\pi(w)\).

For sufficiency use \(H=Q\) (with identity homomorphism) or a finite quotient \(H\) detecting \(\pi(w)\), respectively. Lemma~\ref{model} realizes the equations in the clique-closure OMP of \(G(H)\) and gives the required endpoint inequality. Countability and finiteness follow from the group size and finiteness of the base graphs.
\end{proof}

\subsection{Why nonorthogonality or a witness already in the model does not suffice}
We record two useful distinctions, which explain why the inequality is not simply replaced by an orthogonal difference.

\begin{proposition}\label{barrier}
If \(y=x\cdot g\) for two events in \(D_{00}\) of the forced action, then
\[
           \{r:r\le x,\ r\le y'\}=\{0\}
           =\{r:r\le y,\ r\le x'\}.
\]
Comparable or compatible orbit elements therefore coincide. Every normalized state, where such states exist, is constant along the orbit.
\end{proposition}
\begin{proof}
For a step in \([0,p]\), if \(r\le x,\ r\perp y\), then \(r\le p\wedge y'=p\ominus y=f_{ab}(y)\) and \(r\perp f_{ab}(x)\) since \(r\le x\). Thus the same \(r\) exchanges its two roles. The synchronized list for any word in the two families of square loops and inverses has even length and is defined on both \(x,y\), as both lie in \(D_{00}\). Induction on the steps returns the original role: \(r\le x\cdot g=y\), contradicting \(r\le y'\) unless \(r=0\). The reverse case follows using \(g^{-1}\) starting at \(y\). This proves the displayed assertions, not a claim that the common lower bounds of \(x\) and \(y\) themselves vanish. A strict comparison would give a nonzero relative difference of one below the other complement. Compatible events have a decomposition \(x=c\oplus d,y=c\oplus e\) with \(c,d,e\) pairwise orthogonal; their exclusive parts \(d,e\) must both be zero by the displayed assertion. For a state \(\mu\), one unit step gives \(\mu(f_{ab}(x))=1-\mu(a)-\mu(b)-\mu(x)\); the even loop has affine form \(\mu(x\cdot g)=\mu(x)+\delta\), with \(\delta\) independent of \(x\). Total invertibility gives all integer iterates \(\mu(x\cdot g^n)=\mu(x)+n\delta\) in \([0,1]\), so \(\delta=0\). The state assertion is vacuous when no states exist; the lower-bound assertion is not.
\end{proof}

There is also a nonzero-preserving collapse of the particular witnesses \(G(H)\). For normal strongly irredundant graphs all of whose blocks are four-cliques, an edge-preserving vertex map \(\varphi:G\to G'\) sends each block injectively onto a block. It induces a homomorphism \(\cl_G C\mapsto\cl_{G'}\varphi(C)\) on clique-closure OMPs: given \(C\dot\cup E\) a block, if \(\cl_G C=\cl_G D\) then \(D\dot\cup E\) is another block because it represents an orthogonal unit partition. Both image blocks therefore give the same complement to \(\cl_{G'}\varphi(E)\). This proves well-definedness and complement preservation. Orthogonal sums are represented by unions of cross-adjacent cliques, so they and bounds are preserved; order follows by relative difference. Any nonzero event is represented by a nonempty clique whose image is nonempty, so nonzero values are preserved. In particular the map fixing pins and sending \((u,v,h)\mapsto(u,v,1)\) induces such a homomorphism from \(\PP(G(H))\) to \(\PP(G(1))\). It collapses the two same-base endpoints. Hence any existential positive partial-sum diagram with witnesses already inside this model remains satisfied with the endpoints equal in the collapsed model. Proposition~\ref{barrier} also excludes every nonzero lower-orthogonal separator in any extension preserving the original unit equations. The next construction uses different structural witnesses in an actual extension, rather than a separator within either endpoint.

\section{A seven-triad positive disequality gadget}
Introduce nine fresh symbols \(a,b,c,d,e,f,g,u,v\) in addition to the two endpoint symbols \(O,W\), and prescribe these seven actual nonzero unit tests:
\begin{equation}\label{gadget}
\begin{array}{llll}
(W,a,u), &(O,a,d), &(W,b,v), &(O,b,e),\\
(v,c,d), &(g,c,e), &(f,g,u).&
\end{array}
\end{equation}
Every symbol is required nonzero.

\begin{lemma}[Disequality, arbitrary rank]\label{neq}
Every OMP realizing \eqref{gadget} satisfies \(O\ne W\). No atomicity or nonedge hypothesis is needed.
\end{lemma}
\begin{proof}
Assume \(O=W\). Comparing the first two unit equations by uniqueness of the complement of \(O\oplus a=W\oplus a\) gives \(u=d\); comparing the third and fourth gives \(v=e\). Then the fifth and sixth have the same pair \(v,c=e,c\), so uniqueness of its complement gives \(d=g\). Thus \(u=g\), but the last unit test forces \(g\perp u\), hence \(u\perp u\). A nonzero element cannot be orthogonal to itself, since \(u\le u'\) would make it a nonzero common lower bound of complementary elements. This contradiction uses only complement uniqueness for \emph{actual unit sums}, not a rank bound.
\end{proof}

\begin{lemma}[Gadget graph]\label{graph}
On the eleven distinct vertices \(O,W,a,b,c,d,e,f,g,u,v\), put precisely the edges of the seven triangles in \eqref{gadget}. This is a normal strongly irredundant rank-three atom graph. Its only maximal cliques are the prescribed triangles, and \(O,W\) are nonadjacent.
\end{lemma}
\begin{proof}
The following table lists for each vertex the induced edges inside its entire neighborhood. The endpoints of the listed edges give \emph{all} its neighbors, and there are no other edges in that neighborhood, directly by \eqref{gadget}.
\[
\begin{array}{c|l@{\qquad}c|l}
\toprule
\text{vertex}&\text{neighborhood edges}&\text{vertex}&\text{neighborhood edges}\\
\midrule
O&ad,\ be&W&au,\ bv\\
a&Od,\ Wu&b&Oe,\ Wv\\
c&vd,\ ge&d&Oa,\ vc\\
e&Ob,\ gc&f&gu\\
g&ce,\ fu&u&Wa,\ fg\\
v&Wb,\ cd&&\\
\bottomrule
\end{array}
\]
Thus every triangle is prescribed and every edge lies in exactly one triangle. Every edge has exactly one common neighbor, no four-clique can occur and every vertex is covered. The maximal cliques are exactly the triangles and (A), the singleton-split rule, holds for each. There is no two-plus-two split at rank three, so (R) is vacuous. The known normal orthogonality reconstruction \cite[author version, Def.~2.2, Props.~2.5(5),2.9]{PV} gives the OMP. There is no \(OW\) edge. This is a direct graph proof, not a new general Greechie criterion (compare \cite{Greechie}).
\end{proof}

\section{Attachment and faithful old-sum preservation}
Recall the local normality criterion on rank-at-most-four atom graphs: for each maximal clique \(B\), with \(\NN\) common neighborhood,
\begin{align}
  \NN(B\setminus\{x\})&=\{x\}\quad(x\in B),\tag{A}\\
  \NN(U)&\perp\NN(V)\quad(B=U\dot\cup V,\ |U|=|V|=2).\tag{R}
\end{align}
These are precisely the normality split conditions at this rank with singleton closure (strong irredundancy). Normality reconstructs the OMP \(\mathcal P(G)\) of clique closures \(\operatorname{cl}_G C=\NN_G(\NN_G(C))\), ordered by inclusion with complement \(\NN_G\); its atoms are the singletons \cite{PV}.

\begin{theorem}[Two-point attachment]\label{attach}
Let \(G\) be any normal strongly irredundant graph all of whose maximal cliques have size four. Let \(O,W\) be distinct nonadjacent vertices. Attach the gadget of \eqref{gadget} identifying only its two endpoints with these vertices of \(G\); add its nine fresh vertices and its edges, with no other new edges. Then:
\begin{enumerate}
\item The resulting graph \(\widehat G\) has maximal cliques exactly the old blocks and the seven new triangles, satisfies (A),(R), is strongly irredundant and normal, and has clique number four.
\item The map
\[
 \mathcal P(G)\longrightarrow\mathcal P(\widehat G),\qquad
 \operatorname{cl}_G C\longmapsto\operatorname{cl}_{\widehat G} C
\]
is a well-defined injective order embedding preserving bounds, complement and all defined orthogonal sums. It sends old atoms to the same singletons.
\end{enumerate}
This holds for finite and infinite \(G\).
\end{theorem}
\begin{proof}
Every new edge has at least one fresh endpoint, since \(O,W\) are not adjacent in either graph. No fresh vertex is adjacent to any old vertex other than possibly \(O,W\). Thus a clique containing a fresh vertex is entirely inside the gadget, including its possible old members. Lemma~\ref{graph} identifies its maximal cliques as the seven triangles. An old four-clique cannot be extended by a fresh vertex, and no edge between old vertices has been inserted. This proves maximal-clique description and clique bound.

No fresh vertex can be a common neighbor of both vertices of an old edge: its only possible pair of old neighbors is the nonadjacent \(O,W\). Thus common neighborhoods of old edges and triangles are unchanged, and all old (A),(R) conditions persist. Each new edge includes at least one fresh vertex, and has no common neighbor outside the gadget, so its unique common neighbor is the third vertex of its gadget triangle. This proves (A) on all new blocks; (R) is vacuous there. The stated reconstruction criterion proves normality, irredundancy and rank.

For the map, choose an old block \(C\dot\cup E\) containing the clique \(C\). In the source OMP \(\operatorname{cl}_G C\) and \(\operatorname{cl}_G E\) are complementary. The same block is maximal in \(\widehat G\), so their indicated images are complementary in it. Suppose \(\operatorname{cl}_G C=\operatorname{cl}_G D\). Then \(D,E\) are disjoint and completely cross-adjacent because their atoms lie below complementary events. Their orthogonal union represents the unit and is therefore maximal (an additional neighbor would be a nonzero atom orthogonal to unit). Thus \(D\cup E\) is another old block. Consequently \(\operatorname{cl}_{\widehat G}D\) and \(\operatorname{cl}_{\widehat G}C\) are both the complement of \(\operatorname{cl}_{\widehat G}E\); well-definedness and complement preservation follow.

The two unit-block splits give the trace identity
\[
 \operatorname{cl}_{\widehat G} C\cap V(G)
   =\NN_{\widehat G}(E)\cap V(G)=\NN_G(E)=\operatorname{cl}_G C,
\]
since old adjacency is unchanged. This proves injectivity and reflection of inclusion. If two old events are orthogonal with representatives \(C,D\), their singleton constituents are cross-adjacent, so their sum is represented by \(C\cup D\); the same is true in \(\widehat G\), since closure preserves cross-adjacency. This proves preservation of every defined orthogonal sum. The relative-difference identity for comparable events then proves order preservation. Zero is represented by the empty clique and unit by any old block. Strong irredundancy gives singleton closures. No preservation of general nonorthogonal meets or joins was assumed.
\end{proof}

\paragraph{Consequences for group inputs.}
For any \(P,w\), set \(T^+(P,w)=A(P,w)\cup\{\text{seven tests \eqref{gadget}}\}\), without the explicit inequality. This list consists only of actual nonzero unit tests of lengths four or three. Lemma~\ref{neq} forces the missing inequality in \emph{every} OMP realization. Conversely, every group model used in the sufficient directions of Theorem~\ref{eqgroup} has the required distinct nonadjacent endpoints. Theorem~\ref{attach} gives a normal rank-four extension realizing both the old and new tests. It has nine more atoms and is finite if the old group model is finite. By Theorem~\ref{eqgroup}, \(T^+(P,w)\) has a model iff \(\pi(w)\ne1\), and a finite model iff the word survives in a finite quotient. There is no rank bound in either equivalence. The gadget evades the preceding obstructions by using a different extension and a cancellation contradiction among other nonzero events, not any lower-orthogonal separation of \(O,W\).

\section{Mixed unit tests and clean finite orthoalgebra extensions}\label{sec:clean}
The group-to-test construction in the preceding sections uses four-term and three-term unit equations. This section gives a self-contained passage to purely literal triadic tests and to finite OA extension. We use nonzero binary unit tests only as an intermediate representation; no binary test remains in the final NZ3 system.

\subsection{Prefix reduction to arities two and three}
Denote the intermediate test problem by \(\mathsf{NZ23Test}\). For completeness a test that repeats a label within it is impossible, since its assigned nonzero value would be orthogonal to itself. A singleton unit test forces its label to be unit; if it appears in any other test containing a distinct required nonzero label the system is impossible; otherwise erase that singleton and its isolated label. An empty test cannot sum to nontrivial unit. Empty remaining input has a finite positive model. These cases can be recognized syntactically and sent to fixed positive or negative mixed systems.

For each context \((x_1,\ldots,x_h)\) with \(h\ge4\), introduce fresh \(u_j,v_j\) for \(2\le j\le h-1\), put \(u_1=x_1\), and prescribe
\begin{equation}\label{prefix}
 (u_j,v_j),\quad (u_{j-1},x_j,v_j)\quad(2\le j\le h-1),\qquad (u_{h-1},x_h).
\end{equation}
In a model of the original test, assign \(u_j=x_1\oplus\cdots\oplus x_j\) and \(v_j=u_j'\). The prefix is nonzero because it contains \(x_1\), and its complement is nonzero because it contains a remaining nonzero test summand. Conversely uniqueness of complement in the two tests involving \(v_j\) gives \(u_{j-1}\oplus x_j=u_j\). Induction and the final binary test give the specified full unit sum. All new labels are nonzero and the reduction preserves the model in the same ambient OMP in both directions. Its size is linear in total test occurrences.

\subsection{The clean-source class and its state map}

A linear triadic diagram consists of distinct atom symbols, each in at least one three-label block, any two blocks intersecting in at most one atom. Its associated OA has bounds, distinct atom symbols and distinct formal complementary coatom symbols. Apart from zero sums and complementary sums to one, its defined nonzero proper sums \(a\oplus b=c'\) are exactly the pairs in a block \((a,b,c)\). The table is well-defined by pair uniqueness. It satisfies the OA axioms: apart from cases with zero or a complementary sum, a nonzero first sum is the coatom of the third block atom, and its only possible nonzero next summand is that third atom, so associativity follows from the same block. Complements are unique and no nonzero self-sums occur. The OA is an OMP iff every triangle in the atom adjacency graph is a block: any pairwise orthogonal triple of atoms must sum jointly, which requires the third complementary atom, and if every triangle is already a block then four mutually adjacent distinct atoms are impossible by pair uniqueness. Any nonzero orthogonal family involving a coatom has at most its complementary atom as an additional nonzero member. This verifies both directions of the criterion.

A \emph{clean triadic source} \(E\) has \(k\ge1\) designated defects, each with a six-label set
\[
             (a_{j0},a_{j1},a_{j2},p_{j0},p_{j1},p_{j2})
\]
and its original three tests \((p_{ji},a_{jh},a_{j\ell})\), where \(\{i,h,\ell\}=\{0,1,2\}\). These six-label sets are pairwise disjoint, and each inner label \(a_{ji}\) appears only in its two indicated tests. The ports are \(p_{ji}\). The fully contracted diagram \(H\) deletes the inner labels and substitutes \((p_{j0},p_{j1},p_{j2})\) for the three original tests, retaining every ordinary test. Require that \(H\) is a linear triadic OMP (every triangle is a test); these conditions on the finite diagrams can be checked in polynomial time. In particular the nonlocal triangles of \(E\) are exactly its inner triples: triangles with no inner label are already tests of the contracted graph except for the removed synthetic triangles (none of their edges remains unless prescribed, which linearity and the existing synthetic triple forbid); triangles using an inner label can be inspected using its two prescribed old tests. The source is an OA by the preceding construction.

In any old-sum-preserving image into an OMP, the three inner images are pairwise orthogonal since every inner pair occurs in an old test. Refinement and associativity in the OMP give, suppressing the map on images,
\begin{equation}\label{residual}
 r_j=(a_{j0}\oplus a_{j1}\oplus a_{j2})',
 \qquad p_{ji}=a_{ji}\oplus r_j.
\end{equation}
Indeed the complement of the other two inners is the port and equals the third inner plus the complement of the entire orthogonal family. In an injective image all \(r_j\ne0\); conversely \(r_j\ne0\) separates every pair \(a_{ji},p_{ji}\) in that representation.

Let \(B\) be the incidence matrix of old tests on old atoms and let \(q_j\) be the indicator of the \(j\)-th inner triple. All source states are exactly the nonnegative atom-weight vectors \(s\) satisfying \(Bs=\mathbf1\), with coatom weights determined by complementation and weights on bounds fixed. Indeed these equations are precisely the old additive-sum conditions, and every atom belongs to a test (so its weight cannot exceed one). The uniform vector with all entries \(1/3\) is a state. We impose the condition
\begin{equation}\label{rows}
                  q_j\in\operatorname{rowspan}_{\R} B
                   \quad\text{for each defect }j.
\end{equation}

\begin{lemma}[The contraction and the state condition]\label{statecontract}
There is an old-sum-preserving map \(c:E\to H\), identifying exactly each inner with its corresponding port and the same complementary pairs. Condition \eqref{rows} is necessary for an all-state OMP extension. When it holds, the source states are exactly the states pulled back along \(c\) from \(H\).
\end{lemma}
\begin{proof}
Map each old ordinary atom to itself, each inner to its port, formal coatoms to the complementary labels, and bounds to bounds. Each ordinary test is unchanged, and each old inner test maps to the synthetic port test, so every defined old sum is preserved. The stated fibres are immediate from the formal distinct labels.

If \eqref{rows} fails for defect \(j\), there is a vector \(v\in\ker B\) with \(q_jv>0\), changing its sign if needed. For sufficiently small positive \(\epsilon\), \(s=(1/3)\mathbf1+\epsilon v\) still has all nonnegative entries and \(Bs=\mathbf1\). Its inner triple has total weight \(q_js>1\). In any OMP image the inners sum orthogonally by \eqref{residual}, so every extending normalized nonnegative state has total weight on them at most one. Thus this source state cannot extend.

If \eqref{rows} holds, the total of each inner triple is constant on the affine weight space \(Bs=\mathbf1\), equal to one by the uniform state. Each old inner test then gives the equality of its port weight with its corresponding inner weight. Hence every source state descends to the weights on the contracted atoms, satisfying every ordinary test and the synthetic unit triple. These weights define a state on \(H\). Conversely every state on \(H\) pulls back along the old-sum-preserving \(c\). This proves the assertion.
\end{proof}

It follows that, under \eqref{rows}, any old-sum-preserving map \(f:E\to L\) into an OMP with nonzero \(r_j\) for all defects yields a faithful all-state extension: the diagonal map \(E\to H\times L\) is injective because the only potential collapsed pairs under \(c\) are separated by \(f\), and the pulled-back \(H\)-states extend using the first projection. This observation will also give the reverse reduction.

\subsection{A clean prototype and inclusion transfers}
Use one indexed prototype for a defect. Besides its inner/port labels \(a_i,p_i\), \(i=0,1,2\) cyclic, it has labels \(o_i,q_i,A_i,B_i,C_i\). Its ordinary tests are
\begin{equation}\label{proto}
 (p_i,o_i,q_i),\quad(o_i,A_i,B_i),\quad(q_i,A_{i+1},C_{i+1}),\quad
 (A_0,A_1,A_2),\ (B_0,B_1,B_2),\ (C_0,C_1,C_2).
\end{equation}
The last three tests are each included once. The contracted prototype has eighteen labels and thirteen tests including its synthetic port triple; its old diagram has twenty-one atom labels and fifteen tests. The old OA therefore has 44 events.

The contracted diagram is linear by inspection of the displayed lists. To see that there are no other triangles, consider a vertex \(p_i\): its neighbors are \(o_i,q_i\) forming one adjacent pair, and the other two ports forming another. There are no edges between these pairs. For \(o_i\), its neighbors consist of \(p_i,q_i\) and \(A_i,B_i\), with just those two pair edges; the exterior neighbors of \(q_i\) have index \(i+1\), not \(i\). The case for \(q_i\) is dual. Among the exterior atoms of three types, each \(A_i\) is adjacent to the other two \(A\)'s and the pairs \(o_i,B_i\), \(q_{i-1},C_i\); within its neighbor list the only edges are these three pairs, by the distinct indices and the types in ( \ref{proto}). Each \(B_i\) or \(C_i\) has as neighbors the other two members of its own type and its own exterior-test pair, again with just those two pair edges. This verifies every triangle. Thus the contraction is an OMP.

For the \(i=0,1,2\) inner triple indicator, the vector is half the following integer combination of the old incidence rows: \(+1\) on the three initial inner tests, \(-1\) on the three port tests \((p_i,o_i,q_i)\), \(+1\) on the six \(o,q\) exterior tests, \(-2\) on the \(A\)-test, and \(-1\) on each \(B,C\)-test. At each inner atom it gives \(2\) before division, and at every other atom it gives zero by cancellation. The coefficients sum to two. Thus \eqref{rows} holds independently in every prototype when these tests are included in a larger diagram.

Take disjoint indexed copies of the prototype (the indices now designate defects rather than cyclic positions). For distinct copies \(a,b\) and \(i\in\{1,2\}\), a \emph{transfer request} \((a,b,i)\) introduces four fresh atom symbols \(u,w,v,z\) and three tests
\begin{equation}\label{transfer}
        (p_{a0},u,w),\quad(p_{a2},v,z),\quad(u,v,p_{bi}).
\end{equation}
In any old-sum-preserving OMP image, the first two tests and \eqref{residual} give \(r_a\perp u,v\); the last implies \(r_a\le p_{bi}\). Adding both \(i=1,2\) forces
\[
 r_a\le p_{b1},p_{b2},\qquad r_a\perp a_{b1},\qquad
 r_a\le p_{b1}\wedge a_{b1}'=r_b.
\]
The second assertion follows because \(a_{b1}\perp p_{b2}\) in its old test. Only the relative meet, well-defined for \(a_{b1}\le p_{b1}\), is used. Two opposite such inclusion gadgets force equality of residuals by antisymmetry.

\subsection{Occurrence source for mixed tests}
Let \(\mathcal T\) be a finite nonempty NZ23Test input on \(m\) symbols with \(\nu\) occurrences, \(b\) binary tests and \(t\) ternary tests. Every label occurs. Make \(k=\nu+1\) prototype copies, one carrier copy indexed 0 and a separate copy \(j=1,\ldots,\nu\) for each occurrence. Choose a representative occurrence for each literal symbol. Add:
\begin{enumerate}
\item For every occurrence \(j\), the transfer \((0,j,1)\).
\item For every occurrence \(j\), the two transfers \((j,0,1),(j,0,2)\).
\item For each nonrepresentative occurrence of a symbol, the two inclusion gadgets in opposite directions between it and its representative (four transfers).
\item For each ternary test with occurrence indices \(i,j,\ell\), the ordinary context test \((p_{i0},p_{j0},p_{\ell0})\).
\item For each binary test with occurrence indices \(i,j\), two fresh labels \(z_*,w_*\) and the ordinary tests
\begin{equation}\label{binary}
           (p_{i0},p_{j0},z_*),\qquad (p_{00},z_*,w_*).
\end{equation}
\end{enumerate}
All fresh labels are different per request or occurrence context. Every occurrence uses its own copy even when multiple literal occurrences have the same symbol. The old source uses the three initial inner tests of each prototype; the contraction substitutes its synthetic port triple. Write \(E_{\mathcal T}\) for this source.

\begin{lemma}[Cleanliness, exact size and state condition]\label{cleanbuild}
The construction is a clean triadic OA, its contraction a linear triadic OMP, and it satisfies \eqref{rows}. If \(d=7\nu-4m\), then the number of contracted labels is
\[
 n=18(\nu+1)+4d+2b=46\nu-16m+18+2b,
\]
the old OA carrier has \(2+2n+6k=98\nu-32m+44+4b\) events, and the contracted and old test counts are \(13k+3d+2b+t\) and \(15k+3d+2b+t\). The construction is polynomial-time.
\end{lemma}
\begin{proof}
The number of requests is \(\nu+2\nu+4(\nu-m)=d\). Each adds four labels and three tests. Prototype and binary/ternary context counts give the stated formulas.

All prototype copies are disjoint and linear. Every transfer test contains exactly one old port (two different source ports in its two attachment tests and one port of a different target prototype in its transfer test), and all of its other labels are fresh. Distinct transfer tests from distinct requests share at most one old port, since each contains exactly one old port and all other labels are fresh. Each occurrence context has at most one label per copy, and its occurrence ports appear in no other context. All new binary companion labels are disjoint from other contexts and all requests. The two binary tests share exactly \(z_*\); the carrier attachments of different contexts meet only in \(p_{00}\), which never appears as an occurrence context port. These observations prove linearity.

For triangles in the contraction: a transfer companion \(w\) or \(z\) has exactly its two attachment neighbors and its triangle is specified. In transfer \((a,b,i)\), the neighbor list of \(u\) is \(p_{a0},w,v,p_{bi}\). Its only adjacent neighbor pairs are \(p_{a0},w\) and \(v,p_{bi}\); in particular \(p_{a0}\) and \(p_{bi}\) are in different copies and an index-1 or index-2 port has no old cross-copy port edge. The dual argument for \(v\) uses the source port \(p_{a2}\). For a binary attachment, \(w_*\) has the two neighbors \(p_{00},z_*\). The four neighbors of \(z_*\) are \(p_{i0},p_{j0},p_{00},w_*\), with just the edges in its two specified pairs, since the carrier has no old cross-edge to occurrence ports. Thus every triangle involving any fresh label is a test. A triangle spanning different copies and using only old labels can have cross-copy edges only between occurrence index-zero ports of one context. If two of its vertices belong to one copy, both would have to be its single index-zero port, impossible. If three copies are involved, each of their index-zero ports belongs to at most one occurrence context, so the triangle is itself prescribed. Within one prototype the criterion is already verified. Thus the contraction is a triadic OMP. Restoring initial defects preserves the disjoint six-label sets, their inner occurrence restrictions, and all ordinary tests. The earlier row certificate uses only rows of each unchanged prototype, so \eqref{rows} remains valid. This proves all assertions.
\end{proof}

\begin{theorem}[Forward recovery, including binary contexts]\label{forward}
Every injective old-sum-preserving OMP image of \(E_{\mathcal T}\) gives a nonzero realization of \(\mathcal T\) in an interval of that OMP. No state hypothesis is needed; finite, at-most-countable and arbitrary carrier classes are preserved.
\end{theorem}
\begin{proof}
In such an image all defect residuals \(r_j\) of \eqref{residual} are nonzero. The two inclusion requests from each occurrence to carrier give \(r_j\le r_0\). The equality gadgets identify the residuals of all occurrences of one literal. For every \(j\), the carrier-to-occurrence request gives \(r_0\le p_{j1}\); its old inner test forces \(r_0\perp a_{j0}\).

For a ternary context its three ports form a unit partition, and splitting each into its inner and residual summand by \eqref{residual} gives six jointly orthogonal components. The three residuals therefore sum to the complement of the three index-zero inner images' sum. The carrier is orthogonal to all three inners, so it is at most that residual sum, while all residuals are at most \(r_0\). Their orthogonal sum equals \(r_0\). For a binary context, the second test of \eqref{binary} gives \(r_0\perp z_*\) because \(r_0\le p_{00}\). The first test refines into the two inner pieces, the two residual pieces and \(z_*\), all jointly orthogonal. Since \(r_0\) is orthogonal to the two inners and \(z_*\), it is below the complementary sum \(r_i\oplus r_j\), which is at most \(r_0\); hence equality. Consequently the literal values given by the occurrence residuals realize all contexts as unit tests of the interval \([0,r_0]\). This interval is an OMP and its size cannot exceed the ambient size.
\end{proof}

\subsection{A non-atomic interval-refinement lemma}
The backward direction must work for an arbitrary OMP residual model, not merely an atomistic or finite one. We give its complete construction.

Let \(H\) be a finite linear triadic diagram with at least one test, and \(R\) any OMP. To each base test \(t\) assign a support \(u_t\in R\). A small event is a pair \((e,x)\), where \(e\) is a base atom symbol or the empty tag \(*\), and \(x\le u_t\) for at least one test containing \(e\) (any test if \(e=*\)). Introduce a distinct formal complement of each small event, called large. Write
\[
       R_e=\bigcup_{t\ni e}[0,u_t],\qquad R_*=\bigcup_t[0,u_t].
\]
For each test \(t\) the local model is the product of the Boolean algebra of subsets of its three base atoms and \([0,u_t]\). Embed this local product by mapping its event \((S,x)\) as follows: for \(|S|\le1\), use the corresponding small event with base tag \(S\) (empty or singleton) and residue \(x\); for \(|S|\ge2\), use the formal complement of the small event with base tag \(t\setminus S\) and residue \(u_t\ominus x\). Every local map is injective (small and large tags are disjoint, and both the residual complement and the Boolean complement are injective). All product zero and unit events become respectively the same empty-tag zero event and its formal complement. Local complements are the specified formal complement. Take the union of local partial sum tables under just these identifications.

\begin{lemma}[Interval refinement]\label{refine}
The resulting partial sum table is always an OA, with cardinality
\[
                        2\left(|R_*|+\sum_e |R_e|\right).
\]
Suppose in addition that \(H\) is a triadic OMP, at least one support is \(1_R\), every base \(e\) has a largest incident support \(v_e\), and for any adjacent distinct bases \(e,f\) with unique common test \(t\),
\begin{equation}\label{lowset}
                      [0,v_e]\cap[0,v_f]\subseteq[0,u_t].
\end{equation}
Then the table is an OMP. This holds for possibly infinite, nonatomic \(R\); the target size is at most \(2(n+1)|R|\) where \(n\) is the number of base labels of the diagram \(H\).
\end{lemma}
\begin{proof}
First the union is a partial function. For sums of two small events, if their base tags are disjoint and their union has at most one base, the result is the small event with their union base tag and the unique residue sum in \(R\). If their union has two distinct bases, linearity makes their common supporting test unique, so the resulting large event is unique. A large event is the complement of a small \(b\). A small \(a\) can sum with it in any common product exactly when the base tag of \(a\) is included in the base tag of \(b\) and its residue coordinate is at most that of \(b\); when supported the result is the complement of the small difference (base difference and unique relative OMP difference). Any local sum giving this configuration yields that same value. Two large events cannot be disjoint in one such product, since each has at least two of its three bases. Thus sums that are defined in two different products agree. Local complements agree globally; bounds, commutativity, no nonzero self-sum, and uniqueness of complement follow from the local products and the identified zero and unit. For associativity consider \((a\oplus b)\oplus c\) with intermediate \(w=a\oplus b\). If \(w\) is small, both its summands \(a,b\) are small and their base tags and coordinates are below its own, hence they are also represented in the local product supporting the subsequent addition to \(w\), with their same sum. If \(w\) is large, its small complement \(\bar w\) is represented in the product supporting the first addition; the next summand is small with base and coordinate below those of \(\bar w\), thus it is represented there as well. In either case the entire expression can be rebracketed in one product, establishing the other bracketing with equal value. Commutativity gives the reverse definedness implication. These are the OA axioms. The displayed cardinal counts literal small events, doubled by their distinct formal complements.

For orthocoherence, each event, small or large, has a local representation \((S,x)\) and splits within that product into at most three base singletons \((e,0)\) and one pure residue event \((*,x)\). Zero components can be omitted. This uses an actual residue element, no atomic decomposition. For a finite pairwise orthogonal family of original events, refine them by these decompositions. All the finitely many components remain pairwise orthogonal: in an OA subevents of orthogonal events are orthogonal by partial associativity; within each decomposition orthogonality already holds. Thus no nonzero base component occurs twice. Orthogonality of two distinct base components means that their bases belong to a common test. Orthogonality of two pure residue events implies their residue coordinates are orthogonal in \(R\), as their sum is represented in one local product. Orthogonality of a base event \((e,0)\) and pure residue \((*,x)\) means there is a supporting test at \(e\) with support above \(x\); hence \(x\le v_e\).

If there are no base components, all residues can be placed in a full-support product. If there is one base \(e\), all residues are at most \(v_e\), so put them in a product attaining that support. If there are at least two bases, pairwise adjacency and the triadic OMP property imply they lie in the unique common test \(t\) of any two of them (there can be at most three). Every residue lies below the two largest incident supports of those two bases, so by \eqref{lowset} it lies below \(u_t\). Pairwise orthogonal residue components are jointly summable in \(R\) and their sum is at most the support, by the least-upper-bound property of orthogonal joins. In all cases the components are jointly summable within the selected product. Grouping them back yields a joint sum of the original family by the OA associativity axiom. This is orthocoherence, proving the OMP assertion. The size bound follows from the counting formula and the finiteness of \(H\).
\end{proof}

\subsection{Backward construction of a faithful all-state extension}
\begin{theorem}[Size-class preserving converse]\label{back}
If the mixed literal system \(\mathcal T\) has a nonzero model in an OMP \(R\), then the clean source \(E_{\mathcal T}\) has an injective all-state-preserving OMP extension of size at most \(2(n+1)|R|\), where \(n\) is the number of labels of its contracted diagram (not the number of old source atom labels).
\end{theorem}
\begin{proof}
For each occurrence \(j\ge1\) let \(b_j\in R\) be the literal value (nonzero, agreeing across occurrences), and put \(b_0=1_R\). On the base labels of the contraction give the port coordinates
\[
           x_{p_{j0}}=x_{p_{j2}}=b_j,\qquad x_{p_{j1}}=1_R.
\]
For the old inner labels specify coordinates \(y_{j0}=y_{j2}=0_R,\ y_{j1}=b_j'\). Then \(x_{p_{ji}}=b_j\oplus y_{ji}\) and adjoining \(b_j\) to the three inner coordinates gives one. All other prototype base labels have coordinate zero.

For each transfer \((a,b,i)\) let \(s=x_{p_{bi}}\), the desired support. We have \(b_a\le s\): carrier-to-occurrence transfers target index 1 with coordinate 1; occurrence-to-carrier target coordinates are both 1; transfers among occurrences of the same literal have \(b_a=b_b\), with target coordinate either 1 or \(b_b\). Give its fresh labels \(u,v\) coordinates zero, and \(w,z\) coordinates \(s\ominus b_a\). Every one of its three ordinary tests thus has coordinate sum \(s\). This establishes a concrete realization for every requested inclusion without demanding unrelated literal values commute.

Set the support of each ordinary test equal to the sum of its three base-label coordinates in \(R\), and each synthetic test support to \(1_R\). All the sums exist: prototype port tests have only the port coordinate nonzero, exterior prototype tests have all zero, transfers have the displayed sums, and ternary occurrence contexts sum to one. For binary context \eqref{binary}, give the two fresh labels \(z_*,w_*\) coordinate zero, so the first test sum equals \(b_i\oplus b_j=1_R\), and the second equals \(b_0=1_R\). Hence all occurrence contexts and carrier attachments have full support.

Now verify the hypotheses of Lemma~\ref{refine}. A port has largest incident support \(1_R\) from its synthetic test. Each \(o_i,q_i\) has largest support of its one port test, and other incident tests with zero support. All exterior \(A,B,C\) symbols have only zero support. Every fresh transfer symbol has largest support \(s\) with all its incident tests at that support. Each fresh binary-context label has largest support \(1_R\). Thus every base has a largest incident support. Condition \eqref{lowset} is automatic for full-support tests. In zero-support exterior tests every base pair contains a label whose largest support is zero; for a port test with a lower support each base pair contains one of its two nonports whose largest support is precisely that test's support; in each transfer test every base pair contains a fresh label with largest support exactly \(s\). These cover all lower-support tests. The contraction is a triadic OMP by Lemma~\ref{cleanbuild}, and there is a full-support synthetic test, so the criterion applies.

Map old base atom \(e\) to the small event \((e,x_e)\); map inner atom \(a_{ji}\) to \((p_{ji},y_{ji})\); map coatoms to formal complements and bounds to bounds. Availability follows from the assigned supports. Distinct old base tags give distinct small events; only the paired inner/port labels share a base tag, whose coordinate values differ since \(x_{p_{ji}}=b_j\oplus y_{ji}\) with \(b_j\ne0\). These events have a nonempty base tag, so are nonzero, not unit and distinct from large events. This proves injectivity on all old events. Every ordinary old test partitions a local product by support definition. In the synthetic product, replacing any one of the three inners by its port gives three distinct bases and residual coordinate sum \(1_R\), since the port adds exactly \(b_j\) to that inner's coordinate. Thus all three original inner tests are preserved, along with all ordinary tests, complementary sums and zero sums. The actual residual for copy \(j\) is the small no-base event \((*,b_j)\), and the carrier is \((*,1_R)\).

For every source state, use its contracted base weights given by Lemma~\ref{statecontract} (the row-span condition holds). In each local product, use the Boolean weight of the base subset, ignoring its residual coordinate. This is a normalized additive state without assuming \(R\) possesses any state. It is well-defined across identifications, since the weight on a small event is determined by its base tag only, and on a large event by its complementary small event. Every defined sum comes from a local product, hence these give one global state. Inner images carry the same base weights as the respective ports, as required by \eqref{rows}. Consequently every source state extends to this common target. Lemma~\ref{refine} gives its size. In particular finite and countable carriers are preserved.
\end{proof}

\subsection{Reverse reduction and the resulting polynomial equivalences}
\begin{theorem}[Reverse clean-source reduction]\label{reverse}
For any clean triadic source \(E\) satisfying \eqref{rows}, make a literal NZ3 system \(\mathcal T_E\) using the old atom labels, with all old unit tests, and introduce for each defect four fresh labels \(d_j,s_{j0},s_{j1},s_{j2}\) and the three tests
\begin{equation}\label{revtests}
                           (a_{ji},d_j,s_{ji})\quad(i=0,1,2).
\end{equation}
Require all labels nonzero, not their pairwise distinctness. Then \(E\) has a faithful all-state OMP extension iff \(\mathcal T_E\) has a nonzero OMP realization, separately for finite, at-most-countable and unrestricted carriers. If \eqref{rows} fails, send the negative source to the fixed contradictory triple list \((a,b,c),(a,b,d),(c,d,e)\).
\end{theorem}
\begin{proof}
Given an injective extension, set \(d_j=r_j\) from \eqref{residual} and \(s_{ji}=p_{ji}'\). Injection makes all old atom/port-complement values nonzero and \(r_j\ne0\). By \eqref{residual}, the three added tests are actual unit partitions.

Conversely a nonzero realization maps old atoms to their assigned values, formal coatoms to complementary values and bounds to bounds, giving an old-sum-preserving map \(f:E\to R\) since all old unit tests are realized. Each pair of inners is orthogonal, and \(f(d_j)\ne0\) is orthogonal to each inner by the added tests. The four terms are jointly orthogonal in an OMP, so \(f(d_j)\le r_j\). Thus \(r_j\ne0\) for every \(j\), making the inner/port pairs' images different by \eqref{residual}. Use the diagonal map into \(H\times R\) and the contraction of Lemma~\ref{statecontract}. Only inner/port pairs and corresponding coatom pairs coincide under the contraction; all are separated by \(f\). The diagonal map is therefore injective, preserves old sums, and every old state descends to \(H\) by \eqref{rows} and extends via the \(H\)-projection. Since \(H\) is finite this preserves the indicated carrier-size classes. If \eqref{rows} fails, Lemma~\ref{statecontract} already excludes all-state extension and the fixed triple list is impossible: its first two tests give \(c=d\), while its last requires nonzero \(c\perp d\). Row-span computation is rational linear algebra on the finite incidence matrix.
\end{proof}

\begin{corollary}[Exact equivalence]\label{equiv}
For finite, at-most-countable and unrestricted target OMPs separately,
\[
            \mathsf{NZTest}\equiv_m^p\mathsf{NZ23Test}
                \equiv_m^p\CE\equiv_m^p\NZ.
\]
The transformations for mixed unit tests use Theorems~\ref{forward},\ref{back}, and the clean-to-triadic transformation uses Theorem~\ref{reverse}. Arbitrary model existence coincides with at-most-countable model existence for all these test problems and for the clean extension problem.
\end{corollary}
\begin{proof}
The prefix reduction, the clean construction of Lemma~\ref{cleanbuild} and Theorems~\ref{forward},\ref{back}, and the reverse reduction are polynomial-size procedures, and each proof gives the stated carrier-class equivalence. The identity inclusions of NZ3Test into NZTest complete the cycle. If a finite or countable list of named event values is contained in an arbitrary OMP, close that set and the bounds under complement and defined finite orthogonal sums in successive finite-arity stages. For a finite initial set its closure is at most countable. This is a sub-OMP: any orthogonal pair in the closed set sums inside it, and any relative difference of two comparable members is \((x\oplus y')'\) when \(x\le y\), hence is also in it. All nonzero assigned values stay nonzero. This gives countable realizability for the literal test problems. For the clean problem apply the same equivalence or restrict an extending state's domain to the countable sub-OMP. Finite realizability is not inferred from this argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{headline}]
Theorem~\ref{eqgroup} and Lemma~\ref{neq} give the necessary group conditions for \(T^+(P,w)\), and Theorem~\ref{attach} gives the sufficient model in each size class. The resulting list consists of four-term and three-term positive unit tests. Apply the prefix reduction, the clean occurrence construction, and the reverse reduction of the present section. The forward recovery from any faithful extension never used states; the backward direction extends them all. Thus the claimed equivalences, size classes and polynomial construction follow from Corollary~\ref{equiv}. No rank bound is imposed on arbitrary candidate OMP models in these reductions.
\end{proof}

\section{Decision problems, model size and the fixed instance}\label{sec:conseq}

\subsection{Two distinct group-theoretic decision obstructions}
The Novikov--Boone theorem guarantees a fixed finitely presented group with unsolvable ordinary word problem; see Novikov \cite{Nov} and Boone \cite[p.~207, Result a]{Boone}. Keeping such a presentation fixed and varying \(w\) in Theorem~\ref{headline}, any decision algorithm for arbitrary OMP realizability of NZ3Test would decide whether \(w\ne1\), and hence decide that ordinary word problem. The same holds for arbitrary faithful all-state extension of the resulting clean sources.

For the finite-carrier problems we require a different group-theoretic theorem. Bridson and Wilton \cite[author version v3, p.~2, Theorem A]{BW} prove undecidability of existence of a proper finite-index subgroup of an input finitely presented group. This is equivalent to the existence of a nontrivial finite quotient, by taking the core of such a subgroup (the kernel of the finite coset action). If finite NZ3 realizability were decidable, Theorem~\ref{headline} would decide whether any specified word of a finitely presented group survives in a finite quotient. Given a presentation, ask this question for each of its finitely many generators. At least one affirmative answer is equivalent to the existence of a nontrivial finite quotient, since the images of the generators generate every quotient. Thus finitely many such queries decide the forbidden problem of Bridson--Wilton. The same argument applies to finite faithful all-state extension of the clean sources. No substitution of the ordinary word problem for the finite-quotient question is made. In fact \cite[Theorem~2.1, pp.~5--6]{BW} records a fixed-presentation finite-quotient word problem that is undecidable, which also yields the stronger fixed-presentation special case.

For the general finite OA extension decision problem, an algorithm on all valid finite OA inputs would in particular work on the explicitly constructed clean subclass. Thus it is undecidable, with the exact convention of injectivity and old defined-sum preservation (adding otherwise undefined sums is allowed). The positive instances of the reduction extend all old states; on negative instances no faithful extension exists even without state preservation. Arbitrary and finite satisfiability of unrestricted positive OMP presentations with selected nonzero variables are also undecidable, since literal unit tests are such positive presentations.

\subsection{An explicit word killed in every finite quotient but nontrivial}
To exhibit concrete finite-model failure we use the classical Baumslag--Solitar group \cite{BS}
\[
 Q=\langle s,t\mid r=ts^2t^{-1}s^{-3}=1\rangle,\qquad
 w=[tst^{-1},s]=tst^{-1}s\,ts^{-1}t^{-1}s^{-1}.
\]
Both facts needed about this particular word have short independent proofs.

\begin{lemma}\label{bsword}
The image of \(w\) in \(Q\) is nonidentity, but its image is the identity in every finite quotient of \(Q\).
\end{lemma}
\begin{proof}
In a finite quotient let the corresponding elements be \(S,T\), and let \(n\) be the order of \(S\). Since \(S^2,S^3\) are conjugate, \(n/\gcd(n,2)=n/\gcd(n,3)\). The two gcds must agree, so both equal one. Hence \(\langle S^2\rangle=\langle S^3\rangle=\langle S\rangle\), and the relation implies \(T\) normalizes \(\langle S\rangle\). Thus \(TST^{-1}\) commutes with \(S\), killing \(w\).

For nonidentity let \(S,T\) be permutations on \(\mathbb Z\times\mathbb N_0\). Define \(S(n,k)=(n+1,k)\). For \(n=2m+\epsilon\), \(\epsilon\in\{0,1\}\), write \(2k+\epsilon=3j+\delta\), \(\delta\in\{0,1,2\}\), and put \(T(n,k)=(3m+\delta,j)\). This is a bijection: to invert it, write \(n'=3m+\delta\), then \(3j+\delta=2k+\epsilon\), and recover \((2m+\epsilon,k)\). By the definition \(TS^2=S^3T\), so the group relation holds. With conventional rightmost-first composition, \(G=TST^{-1}\) satisfies
\[
                 GS(0,0)=(3,0),\qquad SG(0,0)=(2,0).
\]
Thus \(G\) and \(S\) do not commute, proving \(w\ne1\) in \(Q\). No classification or residual-finiteness theorem about Baumslag--Solitar groups is required.
\end{proof}

Theorem~\ref{headline} with Lemma~\ref{bsword} gives the explicit finite NZ3 input admitting a countable OMP and no finite OMP of any rank, and the explicit finite clean source admitting a countable faithful all-state extension but no finite faithful extension even without the state requirement. This proves the finite-model statements of Theorem~\ref{headdec}.

\subsection{Effective upper bounds and enumeration status}

\begin{corollary}
Unrestricted NZ3 arbitrary-carrier satisfiability is co-recursively enumerable but not recursively enumerable. Unrestricted finite satisfiability is recursively enumerable but not co-recursively enumerable. The same statements hold for the respective clean-source decision problems. There is no total computable size bound on some finite OMP model of every \emph{finitely satisfiable} NZ3 instance, and no such bound on finite faithful all-state OMP extensions of every \emph{finitely extendible} finite OA.
\end{corollary}
\begin{proof}
The OMP axioms are first-order expressible in an order/complement/bounds language, expressing any required joins and meets by their defining bound formulas. Each finite unit list is expressed by a finite existential sentence asserting nonzero values, orthogonality and unit sums. First-order completeness therefore gives r.e. unsatisfiability of arbitrary-carrier NZ3. By Theorem~\ref{headdec} the satisfiable instances cannot also be r.e. Finite satisfiability is r.e. by enumerating finite OMP tables and assignments; its complement cannot also be r.e. because the decision problem is undecidable. The clean-source statements follow from Corollary~\ref{equiv}.

A total computable size bound on a finite model for every finitely satisfiable NZ3 input would decide finite realizability by finite structure enumeration up to that bound. The argument works whether the bound is in encoding length or number of labels. Similarly, given a finite OA source and a finite candidate target with a proposed faithful injection, all-state extension is decidable: the normalized states of both finite structures are rational polytopes, and the source polytope must be contained in the image of the target polytope under restriction along the injection. This is an exact rational linear-polyhedral containment test. Hence enumeration over finite OMPs of bounded size and their injections is effective. A total computable size bound for all finitely extendible finite OAs would decide that finite-extension predicate, contradicting Theorem~\ref{headdec}.
\end{proof}

\subsection{Sharp contrast with low orthogonal rank}
Although the preceding results concern \emph{unbounded-rank} target classes, the group-action construction supplies a separate low-rank threshold for the literal question. Write \(\mathsf{SAT}_d,\mathsf{SAT}^{\rm fin}_d\) for the NZ3 decision problems with orthogonal rank at most \(d\) in both target classes.
\begin{corollary}
Both problems are decidable and coincide at \(d=3\). For a nonempty satisfiable list with \(n\) labels, a finite rank-at-most-three model exists with at most \(n\) atoms and \(2n+2\) events; the empty list is trivially satisfiable in the two-element Boolean OMP. Both problems are undecidable at \(d=4\), and the restricted finite-model property fails there.
\end{corollary}
\begin{proof}
In rank at most three every nonzero value in a literal triple must be an atom, since splitting one gives four mutually orthogonal nonzero elements. Identify equal label values in a witness and retain only the required unit-test triangles on the resulting at most \(n\) distinct atoms. Each required edge has its unique common neighbor in this graph, since any other such neighbor would also be an actual atom below the complement of that pair in the witness, contrary to its unique complementary atom. Every vertex and edge belongs to a triangle; all maximal cliques are triangles satisfying (A),(R). The clique-closure OMP is finite, and each proper nonzero closure is a singleton or its complement, since every representing clique lies in a prescribed unit triangle. This proves the \(2n+2\) bound and a finite exhaustive decision by partitions of the label symbols. For nonempty inputs rank smaller than three is impossible.

For the rank-at-most-four problem, take the positive mixed-arity unit list \(T^+(P,w)\) from the seven-triad attachment. Replace each four-term test by six literal tests \((a,b,z_{a,b})\) for its pairs, with fresh distinct third labels for all pair occurrences. Retain the seven actual triple tests. In any rank-at-most-four model the four elements in each original four-test are forced pairwise orthogonal and nonzero; their sum must be one by rank, and all are atoms (otherwise splitting one produces five nonzero orthogonal parts). Thus such a model realizes the original positive unit list. Conversely the rank-four group-graph witness with its gadget realizes these pair tests by the complementary sum of the other two block atoms. Every finite quotient witness stays finite. Therefore exactly the same two group characterizations hold for the bounded-rank literal problems. Apply the decision and finite-model arguments above.
\end{proof}
This last bounded-rank argument is separate from the unrestricted NZ3/CleanExt reduction through the carrier-and-transfer construction: the latter, though preserving finite versus arbitrary carriers, need not preserve rank.

\subsection{Exact fixed instance and reproducibility}
For \(Q=\mathrm{BS}(2,3)\) above, \(k=2\), \(|r|=7\), \(|w|=8\) in the explicit displayed strings. The group equations have
\[
 B=16k^2+24k+4\textstyle\sum_j|r_j|+4|w|=172
\]
four-tests and \(M=32k^2+29k+1+4\sum_j|r_j|-m+4|w|=246\) symbols. These counts follow from \(16k^2\) pair-certificates with two fresh variable symbols each, \(8k\) reference blocks with \(1+6k\) references and \(2k\) extra mates, \(8k\) reference path steps with \(6k\) intermediates, \(8k\) diagonal steps with \(7k\) intermediates, \(4\sum_j|r_j|\) relator steps with \(4\sum_j|r_j|-m\) intermediates, \(4|w|\) word-path steps and internal/terminal symbols, and \(8k\) pins. Repeated values in a model are permitted even for different intermediate symbols. The positive gadget adds seven triples and nine fresh symbols. The complete generator expands and verifies every stage of the unrestricted reduction:
\[
\begin{array}{lrr}
\toprule
\text{stage}&\text{tests or blocks}&\text{labels or events}\\
\midrule
T^+\text{ in NZTest}&179\ (172\text{ four},7\text{ three})&255\text{ labels}\\
\text{mixed binary/ternary}&867\ (516\text{ binary},351\text{ triadic})&943\text{ labels}\\
\text{clean contracted graph}&60970&81872\text{ labels}\\
\text{clean OA source}&65142&88130\text{ atom labels}\\
\text{clean OA whole carrier}&&176262\text{ events}\\
T_3\text{ final NZ3 list}&71400&96474\text{ labels}\\
\bottomrule
\end{array}
\]
The mixed stage contains 2085 occurrence incidences and hence gives 2086 prototypes and 10823 transfer requests. The attached machine-readable instance includes the input test lists at all stages, the complete clean source atom-block presentation, its designated defect inner triples and synthetic ports, and the full contracted graph. For a linear triadic OA the carrier and its partial sum table are completely specified by these block data as described in Section~\ref{sec:clean}; the table need not be represented as a dense quadratic-size array.

The reproducibility code checks all contracted triangles, exact old nonlocal triangles, linearity of the two diagrams, the prototype row-span certificate and all counts. It independently checks the eleven-atom gadget's 21 edges and seven triangles, the forced equality trace, and (A) throughout. Additional finite regressions construct group-voltage OMPs over small cyclic and finite nonabelian groups, test all local normality conditions and assigned literal contexts, and check the two-point attachment map on all old events, complements and every defined ordered sum (1011, 1395, 3567 tests in three sample hosts). Separate Boolean tests of the rank-free replacement formulas include zero intermediate events. A small mixed-test regression checks actual local product sum tables and common lower-set inclusions in the interval refinement. The finite checks validate implementations and counts; no decision-theoretic or arbitrary-carrier impossibility claim is inferred from an unsuccessful search.

\section{Discussion}
The construction separates several issues that can otherwise be conflated. Normal rank-four graphs already allow the commuting free-group actions needed to detect word equality, but the key mating formula is not intrinsically atomic. It continues to hold for arbitrary events and arbitrarily large-rank targets, by equality of complementary sub-sums. The old endpoints can be distinguished in an abstract OMP even though every state agrees on them and no positive nonzero orthogonal lower separator exists. The seven-triad attachment realizes a positive cancellation contradiction in different named events, bypassing those restrictions without assuming lattice meets. Finally, the carrier inclusion construction transfers a residual model into a finite source all of whose states survive, even if that residual model is stateless.

In terms of the original finite OA extension problem, the results settle its computable decision predicate negatively: no algorithm decides the set of finite OAs with a finite faithful all-state OMP extension, even in a particularly structured clean subclass. They also exhibit a failure of the implication from arbitrary (equivalently here countable) faithful all-state extendibility to finite faithful all-state extendibility. Neither conclusion is an assertion that all finite OAs extend, nor does undecidability prevent every noneffective structural characterization. The latter is a separate question. In particular we do not claim a classification of arbitrary finite OA sources by structural invariants merely from the reduction.

The results are likewise not conclusions about faithful Hilbert embeddings, finite-dimensional matrix models, compatible residuals restricted to a Boolean algebra, or the unrestricted equational theory of orthomodular \emph{lattices}. Such restrictions have different semantics. The basic Greechie and normality methods, group undecidability theorems, and partial-Boolean/Hilbert-space literature are prior work; the proof here makes a specific abstract group encoding and positive OA-extension transfer explicit. The exact minimum possible test counts or source carrier of a finite-model counterexample, the full complexity degrees of the two r.e.-direction decision problems, and nonalgorithmic source classifications are not addressed in this paper. No international priority assertion is made.

\paragraph{Data and software.} The companion archive contains the explicit instance, generator and regression checks, with a reproduction README and hashes.

\end{document}